\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[margin=1in]{geometry}\usepackage{microtype,xcolor,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink]{cleveref}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Pp}{\mathbb P}\newcommand{\Ee}{\mathbb E}\newcommand{\Rr}{\mathbb R}
\newcommand{\1}{\mathbf 1}

\hypersetup{pdftitle={Coefficient Regimes and Tail Compensation for Rademacher Sums at sqrt(2)},pdfauthor={Robert Barritz},pdfsubject={AI-reviewed candidate; release preparation; AIM-R 2.4.2}}
\title{Coefficient Regimes and Tail Compensation\\for Rademacher Sums at $\sqrt2$}
\author{Robert Barritz}\date{10 October 2026\\\small Published preprint, candidate 2.0-candidate.2}
\begin{document}\maketitle
\begin{abstract}
For a finite normalized Rademacher sum, we study the conjectured strict upper bound $\Pp(X>\sqrt2)\le1/8$ through coefficient restrictions and joint conditional-tail estimates. An exact finite-cover composition reaches $a_3\ge41/100$ for both endpoint conventions; its positive chamber reaches $a_3\ge2/5$. These computer-assisted claims remain conditional on the explicitly identified analytic imports and certificate contracts. We give elementary atom-preserving alternatives on additional domains: a clipped symmetry/moment budget, a negative-chamber six-support classification with one explicit inclusive exception and exact cut equality conditions, and actual-tail loss-versus-gain compensation. Heterogeneous families allow arbitrary finite remainders. The earlier partitioned head-layer method and diffuse bound are retained, while a later finite-cover argument improves the eighth-head cutoff to $3/10$, with a necessary exclusion for inclusive zero-remainder cases. The unrestricted conjecture is not proved.
\end{abstract}
\noindent\textbf{Assurance status.} AI-reviewed candidate under AIM-R v2.4.2; published as a preprint on 10 October 2026. Edition 2.0-review.3 received scoped proof-aware AI acceptance on 10 October 2026. A fresh-context statement-only attack on both papers was subsequently fixed before any proposed proof was supplied to that reviewer. Its independent derivations and bounded searches are distinguished from universal conclusions it did not derive; a separately labelled proof-aware follow-up addresses the reported issues. This derivative updates assurance records; the scientific text is unchanged. No qualified human technical assessment or formalization is recorded; candidate claims have not met established-status requirements. Historical analytic and certificate premises remain where stated. The dated audit supplement binds the pre-correction copies and the current paper-specific assurance records.
\tableofcontents
\section{Question, conventions, and the revised contribution}
Let $X=\sum_{i=1}^n a_i\varepsilon_i$, where the signs are independent and uniform on $\{-1,1\}$ and $\sum_i a_i^2=1$. After sign changes and permutation we assume $a_1\ge\cdots\ge a_n\ge0$ and permit zero padding. Write $t=\sqrt2$. Hollom and Portier's Conjecture 6.1 concerns the strict extremal tail on $[\sqrt2,\sqrt3)$ \cite{HollomPortier}. We address its left endpoint through restricted domains. Strict and inclusive probabilities are always distinguished.

Conditioning on a head gives several events for the \emph{same} tail. Charging them independently can waste both shared coefficient geometry and actual set inclusion. Our two complementary mechanisms are joint head-layer budgets and explicit compensation of mixed-head gains by all-plus losses. The computational compositions use those mechanisms to reduce a continuum of coefficient vectors to finitely many rigorously enclosed cells. The elementary results below exhibit domains where the table and cover dependencies can be removed altogether.

This paper is a revised edition of the September 2026 paper \emph{Aggregate Head Layers for the Strict $\sqrt2$ Rademacher Upper Tail}. The original edition remains frozen. Its elementary layer proof and diffuse computation are retained below. The current broader compositions and their remaining trust obligations are stated first. The complete reading in the packet also reproduces the selected technical proof chain; no original chat is required.

\section{The third-coefficient composition and its trust boundary}\label{sec:composition}
Set $p=a_1,q=a_2,c=a_3,b=a_4$, $S=p+q+c$, $u=S-b-t$, and $L=\sum_{i\ge4}a_i$. The positive chamber includes $u=0$.
\begin{theorem}[RAD-041; finite-cover composition]\label{thm:041}
Subject to the analytic imports and exact whole-root certificate contracts identified below, $c\ge41/100$ implies
\[\Pp(X\ge t)\le\tfrac18,\qquad\Pp(X>t)\le\tfrac18.\]
Inclusive equality occurs exactly when $L\le S-t$, or the nonzero coefficients are $(2,2,2,2,1,1)/\sqrt{18}$. Strict equality occurs exactly when $L<S-t$.
\end{theorem}
\begin{theorem}[RAD-040-P; positive chamber]\label{thm:040}
With the same explicitly scoped trust convention, $c\ge2/5$ and $u\ge0$ imply both bounds in Theorem~\ref{thm:041}. Inclusive equality is equivalent to $L\le S-t$, and strict equality to $L<S-t$.
\end{theorem}
Here \emph{subject to} has content: the analytic inequalities, their event conventions, exact cell domains and acceptance predicates must be valid. Hashes and past acceptance reports establish identities, not these mathematical premises. The main claim ledger records these statements as conditional candidates, rather than established theorems under AIM-R Section 2.

\subsection{An exhaustive composition}
For $c\ge21/50$, the completed $0.42$ composition applies, including its upper $0.43$ and four-head closure. For $41/100\le c<21/50$ there are three exhaustive cases.
\begin{enumerate}
\item $u\ge0$: the fresh positive $0.41$ cover has 1,033 nodes, 517 accepted leaves and no open leaf. Its finite-tail equality argument supplies the support conditions.
\item $u<0$ and $b\le41/100$: the inclusive actual-head bridge and coupled signed-step majorant give a combined whole-root cover with 9,629 nodes, 4,609 accepted bounds, 206 necessary-empty prunes and no open leaf. Every correction cost is below $9999/10000$, so the inclusive probability is strictly below $19999/160000$.
\item $u<0$ and $b>41/100$: the inherited four-head theorem applies. Its sole additional inclusive equality direction is the displayed six-vector, whose third coefficient lies above $0.42$, hence outside this lower strip.
\end{enumerate}
The face $c=0.42$ belongs to the upper composition; $b=0.41$ belongs to the coupled negative branch; $u=0$ belongs to the positive branch. These choices prevent missing boundary faces.

For Theorem~\ref{thm:040}, the positive cover on $[0.40,0.41]$ has 1,503 nodes, 752 accepted leaves and no opens. The positive $[0.41,0.42]$ cover, the $[0.42,0.43]$ cover and the upper $0.43$ theorem complete the range. The extra six-vector has $S=t$ and $u=-b<0$, so it cannot add an equality direction in the positive chamber. Neither composition proves a global $0.40$ cutoff.

\subsection{Why a finite cover is a continuum argument}
Each physical tuple maps to a containing rational root domain after normalization, ordering and chamber restrictions. Binary subdivisions retain both children and cover their parent, with closed faces assigned conservatively. A prune is allowed only when a necessary physical feasibility inequality fails. An accepted cell encloses an analytic bound uniformly over every actual tail permitted by that cell. Rational arithmetic, integer outward roots, knot atoms and immediate right states decide acceptance. The exact tree, ancestry and ordered replacement incidence are independently reconstructible; floating proposals are not accepted predicates.

The positive $0.40$ rank gate uses a concave piecewise maximum for the first-plus-third rank expression. The earlier endpoint formula was invalid at this floor and is replaced everywhere it mattered. Cancellation is valid only at the separately proved $b\le0.13$ gate. The negative cover couples signed tail steps against jointly valid feature budgets; a collection of independently optimistic marginal bounds would not supply its bridge. Full algebraic contracts are in the technical reading and frozen sources.

The retained trust base includes the declared Gaussian comparison, Berry--Esseen estimate, even moments, concentration and central-tail facts, and the frozen Prawitz table at its stated routes. The table has not been freshly reintegrated in this manuscript preparation. Published smoothing and comparison results are credited to Keller--Klein and Bentkus--Dzindzalieta \cite{KellerKlein,BentkusDzindzalieta}; the exact imported formulas and other sources are recorded in the technical sources. Earlier complete closure is included as a sealed nested archive. The new checker does not turn these imported analytic lemmas into mechanically proved mathematics.

\paragraph{Domain of the reusable capped-rank input.}
The generic input is used only with $0\le f\le g$, $f\le c\le g$ and $m\ge3f^2$, where $p\ge q\ge c\ge0$ and $p^2+q^2+c^2\le m$. Its bound is
\[
 p+c\le R_{f,g}(m)=
 \begin{cases}
 f+\sqrt{m-2f^2},&m\le6f^2,\\
 \sqrt{3m/2},&6f^2\le m\le6g^2,\\
 g+\sqrt{m-2g^2},&m\ge6g^2.
 \end{cases}
\]
The zero-mass case is immediate; otherwise maximize $c+\sqrt{m-2c^2}$ on $[f,\min\{g,\sqrt{m/3}\}]$. A dated correction makes the nonnegative floor explicit without editing the frozen source. All actual $.40$ and $.41$ applications already have positive floors.

\subsection{Support equality and atoms}
If $L\le S-t$, the all-plus first-three row always reaches $t$. Every mixed row is strictly below $t$: its largest possible value is $S-2c+L\le2(p+q)-t<t$, since $p+q\le\sqrt{2(1-c^2)}<t$. Thus the inclusive probability is $1/8$. The same reasoning yields strict probability $1/8$ when $L<S-t$. At equality $L=S-t$, the actual finite tail attains $-L$ with positive probability, producing a threshold atom and reducing the strict probability. Necessity uses the quantitative positive-strip loss argument, rather than this elementary sufficiency alone. The exceptional six-vector has inclusive probability $1/8$ and strict probability $3/64$.

\section{Clipped symmetric moments on the negative chamber}\label{sec:clip}
Let $Y=\sum_{i\ge5}a_i\varepsilon_i$ and $V=\Ee Y^2$. For any $d>0$, symmetry and Markov give
\[\Pp(Y\ge d)=\tfrac12\Pp(|Y|\ge d)\le\tfrac12\min\{1,V/d^2\}.\]
When $u<0$, all fifteen non-all-plus four-head rows have positive distances $d_\sigma=t-\sum_{i=1}^4\sigma_i a_i$, because their maximum head is $S-b<t$. Hence
\begin{proposition}[RAD-CLIP]
For an actual tuple in the negative chamber,
\[\Pp(X\ge t)\le\frac{2+\sum_{\sigma\ne(+,+,+,+)}\min\{1,V/d_\sigma^2\}}{32}.\]
A clipped budget at most two proves the endpoint bound, retaining every threshold atom.
\end{proposition}
\begin{proof}
Bound the all-plus conditional probability by one and apply the preceding symmetric bound to each other row; average the sixteen equally likely head patterns. Clipping is valid separately for each row and improves an uncapped second-moment budget. It does not assert simultaneous sharpness of these marginal estimates.
\end{proof}
For every actual normalized sorted tuple with $p\in[.748,.752]$, $q,c\in[.405,.406]$, and $b\in[.248,.252]$, the exact fifteen-row rational enclosure gives
\[\Pp(X\ge t)\le39027/320000<1/8.\]
Use $7071/5000<t$, $V\le50942/10^6$, upper head endpoints on positive signs and lower endpoints on negative signs. The complete integer-checked cost is $190270/100000<2$. Arbitrary finite tails are allowed, subject to actual normalization and sorting. The tuple $(3/4,81/200,81/200,1/4,\sqrt{313}/200,\ldots,\sqrt{313}/200)$ with six final equal entries belongs to this box and defeats the old uncapped budget. The full rational row certificate and interval proof are included.
Clipping does not settle the entire strip. Heads $(.51,.51,.405,.405)$ with 100 copies of $\sqrt{607/400000}$ as tail form an actual normalized residual: four clipped rows alone cost more than $2.6$. This is a failure of a sufficient criterion, not a counterexample to the probability conjecture.

\section{An inclusive six-support kernel}\label{sec:six}
\begin{theorem}[RAD-SIX; negative-chamber six-support classification]
If at most six coefficients are nonzero and $u<0$, then
\[\Pp(X\ge t)\le\tfrac18\]
unless the six-coordinate zero-padded sorted representative is
\[v_*=(2,1,1,1,1,0)/\sqrt8.\]
At $v_*$ the inclusive probability is $5/32$, the strict probability is $1/32$, and the threshold mass is $1/8$. For every vector in the stated chamber, including $v_*$, $\Pp(X>t)\le1/8$.
\end{theorem}
The sole-exception strengthening was derived in the received 9 October 2026 proof-aware AI review, identified by its reviewer as GPT-6 Astra Pro. It is credited separately from our submitted kernel, which imposed $2/5\le c\le81/200$. The complete reviewer note and its source identity accompany this paper; the argument below has also been checked against that note. This is a finite-support theorem, with no arbitrary-tail or worldwide priority inference.
\begin{proof}
Pad to six coefficients $p\ge q\ge c\ge b\ge e\ge f\ge0$, and put $T=p+q+c+b+e+f$, $\kappa=(T-t)/2$. If $T<t$, no sign pattern qualifies. Suppose $T\ge t$. A negative-sign subset qualifies inclusively exactly when its weight is at most $\kappa$.
Every subset with at least three negatives fails: its signed sum is at most
\[T-2(b+e+f)=S-b-e-f\le S-b<t.\]
Every negative pair not containing $f$ also fails, since its signed sum is at most $S-b-e+f\le S-b<t$. Zero coordinates retain their sign multiplicity. Thus, writing
\[m=\#\{a_i\le\kappa\},\qquad r=\#\{a_i+f\le\kappa:a_i\in\{p,q,c,b,e\}\},\]
we have $64\Pp(X\ge t)=1+m+r$. If $m=0$, then $r=0$; if $m>0$, then $r\le m-1$. At most eight patterns qualify for $m\le4$. More than eight require either $m=6,r\ge2$, or $m=5,r\ge3$. If $c=0$, the chamber condition gives $T=p+q<t$, already handled; hence $c>0$ in these cases.

For $m=6,r\ge2$, the successful singleton $p$ and pair $\{b,f\}$ give, by averaging, $q+c+e\ge t$. But normalization and sorting give
\[(q+c+e)^2\le2(2q^2+c^2+2e^2)\le2.\]
Equality in weighted Cauchy--Schwarz would require $q=e=c/2$, contrary to $q\ge c>0$. This case is impossible.

For $m=5,r\ge3$, average the successful singleton $q$ and pair $\{c,f\}$ to obtain $p+b+e\ge t$. If $0<c\le1/\sqrt5$, then on $0\le b,e\le c$,
\[p+b+e\le F_c(b,e):=\sqrt{1-2c^2-b^2-e^2}+b+e.\]
The square root is at least $\sqrt{1-4c^2}\ge c$, so both partial derivatives of $F_c$ are nonnegative. Consequently
\[p+b+e\le\sqrt{1-4c^2}+2c\le\sqrt2,\]
where the last inequality is Cauchy--Schwarz for two nonnegative numbers whose squares sum to one. Equality forces $c=1/(2\sqrt2)$. At this value both partial derivatives are strictly positive throughout the square, forcing $b=e=c$. Equality in the normalization relaxation forces $q=c$ and $f=0$, and then $p=1/\sqrt2$. Thus equality is exactly $v_*$. If $c>1/\sqrt5$, instead
\[(p+b+e)^2\le3(p^2+b^2+e^2)\le3(1-2c^2)<9/5<2,\]
a contradiction.

At $v_*$ multiply by $\sqrt8$. The threshold is four and the nonzero raw coefficients are $(2,1,1,1,1)$. The positive coefficient-two sign and four positive unit signs give one strict success out of32; precisely one negative unit sign gives four threshold patterns. With the coefficient-two sign negative there is no success. Hence the asserted three probabilities follow. Outside this vector there are at most eight inclusive successes out of64. The strict bound follows from inclusion there, and from the explicit $1/32$ count at $v_*$.
\end{proof}
In particular, the inclusive bound holds throughout this negative chamber for every $c\ge2/5$, with no upper cutoff. The exceptional third coefficient is $1/\sqrt8<2/5$.
For $T\ge t$ outside $v_*$, inclusive equality is exactly $(m,r)\in\{(4,3),(5,2),(6,1)\}$. Equivalently its cuts are
\begin{align*}
c+f&\le\kappa<q,\\
\max\{q,b+f\}&\le\kappa<\min\{p,c+f\},\\
\max\{p,e+f\}&\le\kappa<b+f.
\end{align*}
For strict equality require $T>t$ and reverse the endpoint conventions, replacing each left weak inequality by strict and each right strict inequality by weak. These are classifications on the actual constrained domain, not existence claims for every written cut stratum.
For a literal atom control, put $c=b=e=2/5$, $h=t-2/5$, let $f$ be the positive root of $3f^2+2hf+h^2-26/25=0$, and put $p=q=(h+f)/2$. Then $0<f<.01$, the tuple is sorted and normalized, $u=f-c<0$, and $\kappa=c+f$. Its inclusive probability is $1/8$, strict probability $5/64$, and threshold atom $3/64$. A strict support theorem alone cannot prove the inclusive kernel.

\section{Actual-tail compensation and arbitrary-support families}\label{sec:compensation}
For this section assume $c>0$. Write $Z=\sum_{i\ge4}a_i\varepsilon_i$, $\alpha=S-t$ and $\delta_i=2a_i-\alpha$ for $i=p,q,c$. Normalization gives $p+q<t$, hence $\delta_c>\alpha$.
\begin{proposition}[RAD-LOSSGAIN-1]
If $\delta_c\le L<\delta_q$, then
\[\Pp(X\ge t)=\frac{1-\Pp(\alpha<Z<\delta_c)}8,\qquad
\Pp(X>t)=\frac{1-\Pp(\alpha\le Z\le\delta_c)}8.\]
In particular both probabilities are at most $1/8$.
\end{proposition}
\begin{proof}
All mixed first-three rows except the singleton flip of $c$ are strictly excluded by $L<\delta_q$. Symmetry reflects the all-plus inclusive loss to $\{Z>\alpha\}$. The only inclusive gain is $\{Z\ge\delta_c\}$, a subset of that loss. Subtract their exact set difference. For strict success the loss is $\{Z\ge\alpha\}$ and gain $\{Z>\delta_c\}$; their difference is the closed interval. No atom is removed by approximation.
\end{proof}
The identities require neither a probability table nor a rank envelope. They also hold without imposing the positive chamber; our positive application takes $u\ge0$. At $L=\delta_q$ another mixed row may enter, so that boundary is excluded.
A robust positive-chamber family takes $q\in[.499,.501]$, $c\in[.4,.401]$, five tail coefficients in $[.139,.141]$, any additional finite tail of radius at most $.01$, and defines $p$ by norm completion. Uniform rational margins give $\alpha\in(.183,.192)$, $\delta_c\in(.609,.618)$, $L\in[.695,.715]$, $\delta_q>.808$ and $u>0$. Of the 32 signs on the five moderate tail entries, exactly six produce a loss and exactly one produces a gain, uniformly over every value of the extra tail. Both probabilities are $27/256$. This is genuine arbitrary-support coverage beyond the no-gain support condition.
A two-gain extension is also included in the technical reading: when
\[\delta_q\le L<\min\{\delta_p,2(q+c)-\alpha\},\quad L-2b<\delta_c,\quad\delta_q-2b>\alpha,\]
the $q$-gain forces the sign of $b$ positive. Flipping that sign maps it into a disjoint portion of the all-plus loss; the $c$-gain lies in the loss unchanged. Thus the two gains can jointly be charged without duplicating loss mass. The exact endpoint proof and a feasible normalized tube are included; this does not remove the full positive-cover table dependency.
\begin{proposition}[RAD-SIX-CYLINDER]
For six actual heads $p\ge q\ge c\ge b\ge e\ge f$ with sum $T$, and actual remainder $W$ of radius $R$, suppose
\[T-2p+R<t,\quad T-2(e+f)+R<t,\quad T-2c-R>t.\]
Then
\[\Pp(X\ge t)=\frac{5+\Pp(W\ge t-(T-2q))}{64},\quad
\Pp(X>t)=\frac{5+\Pp(W>t-(T-2q))}{64}.\]
Both are at most $3/32$.
\end{proposition}
\begin{proof}
The first inequality excludes the singleton flip of $p$; the second excludes all patterns with at least two negatives. The last guarantees strict success for all-plus and the singleton flips of $c,b,e,f$. Only the $q$ row remains variable. The finite tail attains its support endpoints, so inclusive upper equality is equivalent to $T-2q-R\ge t$ and strict upper equality to $T-2q-R>t$.
\end{proof}
The technical reading supplies a whole heterogeneous neighborhood with $q$ near $.42$, $c$ near $.402$, and later heads near $.30$, $.25$ and $.20$, with arbitrary finite extra tail of radius at most $.01$ and exact norm completion. A seven-coefficient boundary point has inclusive probability $3/32$ and strict probability $11/128$. Those atoms explain why equality conventions belong in every statement.

\section*{Retained aggregate head-layer and diffuse arguments}
The following complete arguments retain the earlier result and its analytic and numerical error budgets. They give a transparent elementary baseline even where the stronger cover now applies.
\section{A joint inequality for symmetric tails}

All tail events in the aggregate argument are strict.  This convention matters
when the distribution has atoms.

\begin{lemma}[Symmetric thresholds]\label{lem:symmetric-thresholds}
Let $Y$ be a symmetric real random variable, let $k\ge2$, and let
$d_1,\ldots,d_k\in\Rr$ satisfy $\sum_{i=1}^k d_i\ge0$.  Then
\[
 \sum_{i=1}^k \Pp(Y>d_i)\le k-1.
\]
Atoms and the degenerate law $Y=0$ are allowed.
\end{lemma}

\begin{proof}
Fix $y>0$ and set
\[
 A(y)=\#\{i:d_i<y\},\qquad B(y)=\#\{i:d_i<-y\}.
\]
Because $-y<y$, one has $B(y)\le A(y)$.  If
$A(y)+B(y)\ge2k-1$, then $A(y)=k$ and $B(y)\ge k-1$.
At least $k-1$ thresholds are then strictly below $-y$, while the remaining
threshold is strictly below $y$.  Consequently
\[
 \sum_{i=1}^k d_i<-(k-1)y+y=-(k-2)y\le0,
\]
contrary to the hypothesis.  Hence
\[
 \frac12\sum_{i=1}^k
 \left(\1_{\{y>d_i\}}+\1_{\{-y>d_i\}}\right)\le k-1.
 \tag{2.1}
\]
At $y=0$, at most $k-1$ thresholds can be negative.  Integrating (2.1)
against the law of $|Y|$, and using the equal conditional weights of $y$ and
$-y$ for $y>0$, proves the result.  The separate observation at zero handles
an atom there.
\end{proof}

\begin{remark}
The constant $k-1$ is sharp for arbitrary symmetric laws and thresholds.  For
example, take $Y=0$ and choose $k-1$ negative thresholds and one positive
threshold so that their sum is zero.
\end{remark}

\section{Partitioned head layers}

Write $X=H+Y$, where
\[
 H=\sum_{i=1}^m a_i\varepsilon_i,
 \qquad S=\sum_{i=1}^m a_i,
\]
and $Y$ is the independent symmetric remainder.  If the negative coordinates
of a head pattern form $A\subseteq[m]$, then the corresponding conditional
event is
\[
 Y>d_A,
 \qquad d_A=t-S+2\sum_{i\in A}a_i.
 \tag{3.1}
\]

\begin{proposition}[Partitioned layer]\label{prop:partition-layer}
Suppose $r$ divides $m$, put $k=m/r\ge2$, and assume
\[
 kt-(k-2)S\ge0.
 \tag{3.2}
\]
Then
\[
 \sum_{\substack{A\subseteq[m]\\|A|=r}}\Pp(Y>d_A)
 \le \binom{m}{r}\frac{k-1}{k}.
 \tag{3.3}
\]
\end{proposition}

\begin{proof}
Partition $[m]$ into $k$ disjoint sets of size $r$.  For every such partition,
the sum of its thresholds is
\[
 \sum_A d_A=k(t-S)+2S=kt-(k-2)S,
\]
which is nonnegative by (3.2).  Lemma~\ref{lem:symmetric-thresholds} bounds
the sum of the corresponding $k$ tail probabilities by $k-1$.  Under uniform
averaging over all partitions, a fixed $r$-set appears with probability
$k/\binom{m}{r}$.  Averaging the last inequality and rearranging gives (3.3).
\end{proof}

\begin{corollary}[Eight-head pair layer]\label{cor:eight-layer}
Let $t=\sqrt2$ and $m=8$.  For every eight-coordinate head contained in a
normalized full sum, and every independent symmetric remainder,
\[
 \sum_{1\le i<j\le8}
 \Pp\!\left(Y>\sqrt2-S+2(a_i+a_j)\right)\le21.
 \tag{3.4}
\]
\end{corollary}

\begin{proof}
Take $r=2$ and $k=4$.  Cauchy--Schwarz gives
$S\le\sqrt8=2\sqrt2$, so $4\sqrt2-2S\ge0$.  Proposition
\ref{prop:partition-layer} gives $\binom{8}{2}(3/4)=21$.
Equivalently, among the $105$ perfect matchings of eight vertices, each edge
occurs in $15$; every matching has four thresholds with nonnegative sum and
therefore costs at most $3$.
\end{proof}

The constant $21$ cannot be improved for arbitrary heads contained in a
normalized full sum and symmetric remainders.  With zero remainder and head direction
$(2,1,1,1,1,1,1,1)$, exactly the $21$ pairs among the seven unit coordinates
contribute.

\section{An eight-coefficient endpoint theorem}

\begin{theorem}\label{thm:eight}
Let $X=\sum_{i=1}^n a_i\varepsilon_i$ be a normalized finite Rademacher sum
with $n\ge8$ and $a_1\ge\cdots\ge a_n\ge0$.  If
\[
 a_8^2\ge\frac{43}{400},
\]
then
\[
 \Pp(X>\sqrt2)
 <\frac{1597}{12800}
 <\frac18.
 \tag{4.1}
\]
\end{theorem}

\begin{proof}
Put
\[
 c=\frac{43}{400},\qquad h=\sqrt c=\frac{\sqrt{43}}{20},
 \qquad Y=\sum_{i>8}a_i\varepsilon_i,
 \qquad v=\operatorname{Var}Y,
 \qquad V=1-8c=\frac7{50}.
\]
Since the first eight squared coefficients are at least $c$, one has
$0\le v\le V$.  If the negative head coordinates form
$A\subseteq[8]$, conditioning on the first eight signs gives
\[
 \Pp(X>\sqrt2)=2^{-8}\sum_{A\subseteq[8]}\Pp(Y>d_A),
 \qquad
 d_A=\sqrt2-\sum_{i=1}^8a_i+2\sum_{i\in A}a_i.
 \tag{4.2}
\]
If $|A|=r<8$, then $\sum_{i\in A}a_i\ge rh$, and Cauchy--Schwarz gives
\[
 \sum_{i\notin A}a_i
 \le\sqrt{(8-r)\sum_{i\notin A}a_i^2}
 \le\sqrt{(8-r)(1-v-rc)}.
\]
Consequently $d_A\ge T_r(v)$, where
\[
 T_r(v)=\sqrt2+rh-\sqrt{(8-r)(1-v-rc)}\quad(r<8),
 \qquad T_8(v)=\sqrt2+8h.
 \tag{4.3}
\]

For a Rademacher remainder $Y=\sum_jb_j\varepsilon_j$,
\[
 \Ee Y^6
 =\sum_jb_j^6+15\sum_{i\ne j}b_i^4b_j^2
 +90\sum_{i<j<k}b_i^2b_j^2b_k^2
 \le15v^3.
\]
Thus, for $t>0$, symmetry and Markov's inequality give
\[
 \Pp(Y>t)=\frac12\Pp(|Y|>t)
 \le\frac{15}{2}\left(\frac{v}{t^2}\right)^3.
 \tag{4.4}
\]

We next record the variance monotonicity needed for $r\ge3$.  For $r<8$ put
\[
 q=\sqrt2+rh,\qquad A_r=(8-r)(1-rc),\qquad
 s(v)=\sqrt{A_r-(8-r)v}.
\]
Then $T_r(v)=q-s(v)$ and direct differentiation gives
\[
 \frac{d}{dv}\frac{v}{T_r(v)^2}
 =\frac{q-A_r/s(v)}{T_r(v)^3}.
 \tag{4.5}
\]
For $v\le V$, one has $s(v)\ge(8-r)h$.  It is enough to check
\[
 \sqrt2h+2rh^2>1
 \tag{4.6}
\]
at $r=3$, where
\[
 \sqrt2h+6h^2=\frac{\sqrt{86}}{20}+\frac{129}{200}>1.
\]
Indeed, (4.6) implies
\[
 \frac{A_r}{s(v)}
 \le\frac{A_r}{(8-r)h}
 =\frac{1-rc}{h}<q.
\]
Also $A_r/s(v)\ge s(v)$, so $T_r(v)>0$ and (4.5) is positive.
The case $r=8$ is immediate.  Therefore $v/T_r(v)^2$ increases on
$[0,V]$ for every $r\ge3$.

Define $v_0$ by $T_2(v_0)=0$.  Direct calculation gives
\[
 v_0=\frac{57-5\sqrt{86}}{150},\qquad
 \frac{177}{2500}<v_0<\frac{709}{10000}.
 \tag{4.7}
\]
The bounds follow from
$9273/1000<\sqrt{86}<2319/250$.  Moreover,
\[
 T_2'(v)=\frac{3}{\sqrt{6(1-v-2c)}}>0,
\]
so $T_2$ is negative below $v_0$, zero at $v_0$, and positive above it.

Suppose first that $0\le v<v_0$.  Charge the zero- and one-negative layers
trivially, for a total of $9$, and use Corollary~\ref{cor:eight-layer} to
charge the complete two-negative layer by $21$.  By (4.5)--(4.6), the
sixth-moment costs for $r\ge3$ are largest at $v_0$.  The following rational
enclosures give $T_r(v_0)>d_r$:
\[
\begin{array}{c|cccccc}
 r&3&4&5&6&7&8\\ \hline
 u_r&17417/10000&14131/10000&10841/10000&377/500&1051/2500&--\\
 d_r&131/200&131/100&49/25&131/50&82/25&403/100
\end{array}
\tag{4.8}
\]
Here $\sqrt2>707/500$, $h>1639/5000$, and, for $r<8$,
\[
 u_r^2>(8-r)\left(1-\frac{177}{2500}-rc\right),
 \qquad \frac{707}{500}+r\frac{1639}{5000}-u_r>d_r.
\]
The $r=8$ entry is direct.  All comparisons are strict rational
inequalities after squaring.  With $v_0<709/10000$, (4.4) gives
\[
 \sum_{r=3}^8\binom8r\Pp(Y>T_r(v))
 <\sum_{r=3}^8\binom8r\frac{15}{2}
 \left(\frac{709/10000}{d_r^2}\right)^3
 <\frac{97}{50}<2.
 \tag{4.9}
\]
Thus the conditional sum in (4.2) is less than
$9+21+97/50=1597/50$.

Now suppose that $v_0\le v\le V$.  Since $T_2(v)\ge0$, symmetry charges
each of the $28$ two-negative branches by at most $1/2$.  The first three
layers therefore cost at most $1+8+14=23$.  At $V=7/50$,
\[
 T_3(V)>\frac34,\qquad T_4(V)=\sqrt2,\qquad
 T_5(V)>2,\qquad T_r(V)>\frac{27}{10}\quad(r\ge6).
 \tag{4.10}
\]
These follow from $T_r(V)=\sqrt2+(2r-8)h$, together with
$\sqrt2>707/500$, $h>327/1000$, and $h<41/125$.
Equations (4.4)--(4.6) now give
\begin{align*}
 \sum_{r=3}^8\binom8r\Pp(Y>T_r(v))
 &\le\frac{56\cdot15}{2}
       \left(\frac{7/50}{(3/4)^2}\right)^3
 +\frac{70\cdot15}{2}
       \left(\frac{7/50}{2}\right)^3\\
 &\quad+\frac{56\cdot15}{2}
       \left(\frac{7/50}{4}\right)^3
 +\frac{37\cdot15}{2}
       \left(\frac{7/50}{(27/10)^2}\right)^3\\
 &<\frac{167}{25}<9.
 \tag{4.11}
\end{align*}
Hence this case gives a conditional sum below
$23+167/25=742/25$.  Dividing the two case bounds by $2^8$ yields
\[
 \Pp(X>\sqrt2)
 <\max\left\{\frac{1597}{12800},\frac{371}{3200}\right\}
 =\frac{1597}{12800}<\frac18.
\]
The proof includes $a_8^2=43/400$, $v=v_0$, $v=V$, and $v=0$.
\end{proof}

\begin{remark}
The hypothesis forces the first eight coordinates to carry at least $43/50$
of the variance, but it imposes no dimension or lattice condition on the
remainder.  It also allows moderate asymmetry: at the coefficient boundary,
$a_1/a_8$ can be as large as
$\sqrt{(99/400)/(43/400)}=\sqrt{99/43}$.
No optimality of $43/400$ is asserted.
\end{remark}

\section{A diffuse coefficient corollary}

The next result uses the Prawitz smoothing inequality established by Keller
and Klein \cite[Proposition 4.2]{KellerKlein}.  We include the specialization
and its error budget to make the computer-assisted dependency explicit.

\begin{theorem}\label{thm:diffuse}
Let $X$ be a normalized finite Rademacher sum.  If
\[
 \max_i|a_i|\le\frac6{25},
\]
then
\[
 \Pp(X\ge\sqrt2)<\frac{31}{250}<\frac18.
 \tag{5.1}
\]
\end{theorem}

\begin{proof}
Zero coefficients may be discarded.  For a normalized Rademacher sum with
largest coefficient $a$, Keller and Klein's proposition gives, for $T>0$,
$q\in[0,1]$, and $x\in\Rr$,
\[
 \Phi(x)-\Pp(X<x)\le S_1+S_2+S_3+S_4,
 \tag{5.2}
\]
where
\begin{align*}
 S_1&=\int_0^q |k(u,x,T)|g(Tu)\,du,\\
 S_2&=\int_q^1 |k(u,x,T)|h(Tu)\,du,\\
 S_3&=\int_0^q k(u,x,T)e^{-(Tu)^2/2}\,du,\\
 S_4&=\Phi(x)-\tfrac12,
\end{align*}
and
\[
 k(u,x,T)=\frac{(1-u)\sin(\pi u-Tux)}{\sin(\pi u)}
 -\frac{\sin(Tux)}\pi.
 \tag{5.3}
\]
The functions $g$ and $h$ are the coefficient-sensitive characteristic
function envelopes in \cite[Proposition 4.2]{KellerKlein}.  Their bound is nondecreasing in $a$.  Here is the short verification.
For $0<z<\pi/2$, put $\psi(z)=\log(\cos z)/z^2$.  The sign of
$\psi'(z)$ is the negative of
\[
 q(z)=z\tan z+2\log(\cos z).
\]
Since $q(0)=0$ and $q'(z)=z\sec^2z-\tan z>0$, $\psi$ decreases.
For $\pi/2<z<\pi$, put $\chi(z)=\log(-\cos z)/z^2$.  The
numerator of $\chi'(z)$ is
$-z\tan z-2\log(-\cos z)$; it decreases to zero as $z\uparrow\pi$,
and is therefore positive.  Thus $\chi$ increases.  Because
$a^{-2}\log|\cos(av)|=v^2\psi(av)$ or $v^2\chi(av)$ on the
respective branches, the first cosine envelope decreases with $a$ and
the negative-cosine envelope increases with $a$; the Gaussian branch is
independent of $a$.  Consequently both $g$ and $h$ are nondecreasing in
the coefficient bound.  It therefore suffices to set $a=6/25$.

Since $1-\Phi(x)+S_4=1/2$, (5.2) yields
\[
 \Pp(X\ge x)\le\frac12+S_1+S_2+S_3.
 \tag{5.4}
\]
Take
\[
 a=\frac6{25},\qquad x=\sqrt2,
\qquad T=13,\qquad q=\frac15.
\]
Writing $M_1,M_2,M_3$ for the corresponding midpoint sums, the supplied
Arb/FLINT program evaluates ball enclosures at $128$-bit precision and gives
\begin{align*}
 M_1&<0.001967403815903,\\
 M_2&<0.003147164735266,\\
 M_3&<-0.382145310063322.
\end{align*}
Following the midpoint argument in \cite[Appendix B.2]{KellerKlein}, if
$f$ is $B$-Lipschitz on $[c,d]$, then the $N$-point midpoint error is at
most $B(d-c)^2/(4N)$.  This follows by integrating the pointwise bound
$|f(u)-f(m_j)|\le B|u-m_j|$ on every grid cell.  Absolute value preserves
a Lipschitz constant, as does the maximum of continuous branches with the
same bound.  Thus zeros of $k$ and branch joins of $h$ cause no
differentiability assumption.  For the present parameters, the elementary
Lipschitz bounds
\[
 B_1\le400,\qquad B_2\le223,\qquad B_3\le168
\]
are valid.  To see the envelope part directly, for $0<a<1$,
\[
 |\cos z|^{1/a^2-1}|\sin z|\le a;
\]
after squaring, the maximum occurs at $\cos^2z=1-a^2$.  Thus the
non-Gaussian branch of $|(h(Tu))'|$ is at most $T$.  The deliberately coarse
first bound uses $|(g(Tu))'|\le2T$ on $[0,q]$, so it does not depend on
cancellation between the two terms in $g'$.  The bounds for $k$ and $k'$ in
\cite[Appendix B.2]{KellerKlein}, together with
$\sqrt2<1.415$ and $3.14<\pi<3.142$, give the three displayed integers; an
exact rational checker records the substitutions.  With
$(N_1,N_2,N_3)=(10000,100000,10000)$, the total
quadrature allowance is
\[
 \frac{400(1/5)^2}{4(10000)}+
\frac{223(4/5)^2}{4(100000)}+
\frac{168(1/5)^2}{4(10000)}=0.0009248.
\]
Let $E_j$ denote the respective three summands in this allowance.  The
Lipschitz midpoint estimate gives $|S_j-M_j|\le E_j$.  Hence
\[
 \Pp(X\ge\sqrt2)
 \le\frac12+M_1+M_2+M_3+E_1+E_2+E_3
 <0.123894058488<0.124=\frac{31}{250}.
\]
This proves (5.1), including possible atoms at the endpoint.
\end{proof}

\section{The stronger eighth-head cover and remaining frontier}
The later finite-cover statement RAD-EIGHT-COVER is: $a_8\ge3/10$ implies
\[\Pp(X>t)<31999/256000<1/8.\]
If the after-eight variance is positive, the same inclusive bound holds. At zero remainder variance, an unrestricted inclusive conclusion is false: eight equal $1/\sqrt8$ coefficients give inclusive probability $37/256$ and strict probability $9/256$.
The cover combines the asymmetric $a_1\ge1/2$ route with low, middle and high remainder-variance domains. Its middle root covers $a_1\in[.3,.5]$, variance in $[.04,.18]$, and the seven-head sum in $[2.1,2.65]$. A complete 9,173-node tree has 3,655 accepted witnesses, 932 necessary-empty prunes and no open leaves. Atom-safe affine/quartic majorants and central interval constraints give a strict conditional budget below $31999/1000$. The outer variance routes and exact boundaries are included in the technical reading. This candidate remains subject to those exact certificate contracts and the declared published analytic imports; the current preparation does not claim a fresh replay of all its historical suites.

The global $0.405$ and $0.40$ third-coefficient targets remain open. Elementary partial domains below $0.41$ do not automatically compose to a full strip. The most useful next proof question is a joint actual-tail inequality on the complement of the support, moment and compensation domains, followed by a controlled exact cover if needed. The full strict endpoint conjecture and unrestricted diffuse cutoff $\max a_i\le1/\sqrt8$ are not claimed. Exact equality/atom statements should remain part of any extension.

\appendix
\section{Atom-preserving analytic additions in full}
The following detailed arguments use the compact notation of their frozen proof sources. They include quantified feasible families and every endpoint distinction, rather than relying on numerical samples.
\subsection*{Exact target and actual outcome}

The universal target remains every finite sorted normalized Rademacher tuple with .405\(\le\)c=a3\(\le\).41, b=a4\(\le\)c, and u=p+q+c-b-$\sqrt{2}$<0. It is not proved here. A new arbitrary-tail analytic leaf and a complete rational head box are proved, including literal feasible vectors outside ALL listed previously closed leaves. An explicit feasible residual also shows why this partial result is not a full .405 theorem. Outcome: REDUCED GAP / analytic PROOF CANDIDATE for the stated new chamber.

\subsection*{Proposed analytic lemma and proof}

Let Y be any symmetric independent remainder with variance V\(\ge\)0. For every d>\allowbreak{}0, symmetry and Markov give

  P(Y\(\ge\)d)=P(|Y|\(\ge\)d)/2 <= (1/2) min(1,V/d\textasciicircum{}2).

This includes every threshold atom. The clipping by 1 is essential: symmetry alone gives P(Y\(\ge\)d)\(\le\)1/2, whereas uncapped V/(2d\textasciicircum{}2) can exceed this. No coefficient cap or finite-tail length is needed for this scalar inequality. Its single-row bound is sharp among arbitrary symmetric laws of variance V: for V\(\le\)d\textasciicircum{}2 use mass V/(2d\textasciicircum{}2) at each of +-d and the rest at zero; for V\(\ge\)d\textasciicircum{}2 use +-$\sqrt{V}$. No claim of simultaneous sharpness for multiple thresholds or realizability of those extremal laws as Rademacher tails is made.

Condition on the first four signs. For each non-all-plus sign pattern sigma write $h_\sigma$ for its signed head sum and $d_\sigma$=$\sqrt{2}$-$h_\sigma$. In the strict negative chamber all fifteen $d_\sigma$ are positive. Bound the all-plus conditional event by 1 and the other rows by the preceding inequality. Thus

  P(X\(\ge\)$\sqrt{2}$) <= [2+sum\_\allowbreak{}sigma min(1,V/$d_\sigma$\textasciicircum{}2)]/32.

Consequently the NEW sufficient condition

  sum\_\allowbreak{}(sigma \(\ne\) ++++) min(1,V/$d_\sigma$\textasciicircum{}2) <= 2

proves the inclusive target. It contains the old uncapped reciprocal-square leaf, but is strictly stronger as the examples below prove. It preserves atoms without a strict-to-inclusive conversion. A strict inequality in this finite budget gives the corresponding explicit probability margin. The proof applies to arbitrary finite Rademacher tails and even to a larger class of symmetric remainders.

\subsection*{A complete exactly certified arbitrary-tail head box}

Consider all actual sorted normalized tuples whose first four coordinates satisfy

  748/1000\(\le\)p\(\le\)752/1000,
  405/1000\(\le\)q,c\(\le\)406/1000, q\(\ge\)c,
  248/1000\(\le\)b\(\le\)252/1000.

Every after-four coefficient may be arbitrary subject to the actual sorting cap \(\le\)b, finite length and norm completion. This is a full quantified probability domain, not a finite set of vectors. It lies in the requested c strip and automatically in u<0, since S-b\(\le\)1.316<$\sqrt{2}$. Normalization gives .04132\(\le\)V\(\le\).050942=50942/1000000. In particular this box has no V=0 point. Every actual b\(\le\)c remains ordered; the larger full target retains b up to .41 outside this particular subdomain.

Take the exact lower bound TL=7071/5000<$\sqrt{2}$, verified by 7071\textasciicircum{}2=49999041<50000000. For each nonempty negative-head mask I, maximize $h_\sigma$ over the independent head intervals, using upper endpoints on positive signs and lower endpoints on negative signs. Set $D_I$=TL-$h_{\mathrm{upper}}$. Every $D_I$ is positive. Then V/$d_I$\textasciicircum{}2\(\le\)Vmax/$D_I$\textasciicircum{}2, and min(1,.) is increasing, so outward substitution is sound. The complete 15-row rational certificate records $D_I$=$r_I$/5000 and budgets $k_I$/100000 satisfying

  min(1, Vmax/$D_I$\textasciicircum{}2) <= $k_I$/100000.

For $k_I$<100000 this is checked by the integer inequality

  $k_I$*1000000*$r_I$\textasciicircum{}2 >= 100000*50942*25000000;

for $k_I$=100000 it follows directly from clipping. The saved exact checker reconstructs every $h_{\mathrm{upper}}$ and the variance cap, verifies all rows and their total. The total is 190270/100000<2. Therefore the whole box satisfies

  P(X\(\ge\)$\sqrt{2}$) <= 39027/320000 < 1/8.

This removes all Gaussian/Prawitz, probability tables, first-crossing, rank envelopes and grid ancestry premises on this head box. It does not imply deletion of any whole old leaf unless its domain is contained here. The sharp U/R gates are compatible imported information but are not load-bearing in this independent new leaf.

\subsection*{Genuine new coverage outside every listed old leaf}

Take the actual ten-coordinate tuple

  (3/4,81/200,81/200,1/4, sqrt(313)/200 repeated six times).

It is sorted, has norm squared 9/16+2(6561/40000)+1/16+6(313/40000)=1, and belongs to the certified box. Its u=131/100-$\sqrt{2}$<0, V=939/20000=.04695, after-four tail radius R4=6sqrt(313)/200, and delta=$\sqrt{2}$-131/100.

It is outside every previously listed leaf:

\begin{itemize}[leftmargin=*]
\item Support is 10, exceeding five, and V>\allowbreak{}0.
\item Since sqrt(313)/200>\allowbreak{}2/25, R4>\allowbreak{}12/25=.48, while delta<21/200=.105 using $\sqrt{2}$<283/200. Thus R4<delta fails.
\item The single row flipping b already makes the old uncapped sum exceed two: V/delta\textasciicircum{}2 > (939/20000)/(441/40000)=626/147>\allowbreak{}2.
\item The after-three radius is L3=1/4+R4>\allowbreak{}73/100, whereas 2v3=2(1/16+939/20000)=2189/10000. Thus L3\textasciicircum{}2>\allowbreak{}2v3, despite c being above the old algebraic floor.
\item For the generic five-head cylinder leaf, e=sqrt(313)/200 and R5=5e. Its first forbidden bound is T5-2q+R5=1+6e>\allowbreak{}1.48>\allowbreak{}$\sqrt{2}$, so that known conjunction fails. The second bound also fails: T5-2(b+e)+R5=1.31+4e>\allowbreak{}1.63>\allowbreak{}$\sqrt{2}$.
\end{itemize}

The new chamber therefore has nonempty coverage beyond the UNION of the stated known leaves. It does not merely rediscover a support-five or concentration result. The probability conclusion for this tuple comes from the whole-box proof, not from sampling its signs.

\subsection*{An actual residual outside old and new leaves}

The method is not complete. Take heads (51/100,51/100,81/200,81/200) and append 100 copies of sqrt(607/400000). This actual sorted 104-coordinate tuple has after-four V=607/4000=.15175, norm exactly one, and S-b=51/50<$\sqrt{2}$. Its tail coefficient is below .04 and hence below b. Its R4\textasciicircum{}2=100V=607/40>\allowbreak{}9, so R4>\allowbreak{}3. It fails the old support, zero-variance and support-radius leaves; it also fails concentration and the five-head cylinder condition (already the first bound is .81+R4>\allowbreak{}$\sqrt{2}$).

The new clipped criterion fails too. The singleton b,c thresholds are $\sqrt{2}$-1.02<.395; each clipped term is >\allowbreak{}.9 because .15175>\allowbreak{}.9(.395)\textasciicircum{}2 and .9<1. The singleton p,q thresholds are $\sqrt{2}$-.81<.605; each term is >\allowbreak{}.4 because .15175>\allowbreak{}.4(.605)\textasciicircum{}2. Thus these four terms alone sum to more than 2.6. This is an explicit nonempty residual, not a probability counterexample. No claim that its actual probability exceeds 1/8 is made.

\subsection*{The earlier kernel and its reviewer strengthening}
The complete sole-exception proof now appears in Section~\ref{sec:six}. The submitted narrower kernel note is retained exactly in the support packet as historical evidence. Its zero-padding comparison is conformed in the present exposition to $S-b-e-f\le S-b<t$; the earlier first strict sign was only a typographical error. The original $2/5\le c\le81/200$ atom control and cut conditions remain valid. No later tail neighborhood is inferred merely by normalizing this six-support theorem: each has its own support inequalities below.

\subsection*{General six-head statement}

Let p\(\ge\)q\(\ge\)c\(\ge\)b\(\ge\)e\(\ge\)f\(\ge\)0 be six heads of an actual finite normalized sorted tuple, T=p+q+c+b+e+f, and let W be its arbitrary finite remainder after head six with support radius R=sum\_\allowbreak{}(i\(\ge\)7) ai. Suppose

\begin{quote}\small T-2p+R<t,\end{quote}
\begin{quote}\small T-2(e+f)+R<t,\end{quote}
\begin{quote}\small T-2c-R>\allowbreak{}t,                 t=$\sqrt{2}$.\end{quote}

Then the only head cylinder with nonconstant success is the singleton flip of q. Precisely,

\begin{quote}\small P(X\(\ge\)t)=[5+P(W\(\ge\)t-(T-2q))]/64,\end{quote}
\begin{quote}\small P(X>\allowbreak{}t) =[5+P(W> t-(T-2q))]/64.\end{quote}

In particular both probabilities are \(\le\)3/32<1/8. Equality at the upper bound3/32 holds for the inclusive event iff T-2q-R\(\ge\)t, and for the strict event iff T-2q-R>\allowbreak{}t.

Proof. Flipping p alone cannot succeed even at W=R by the first condition. Every pattern with at least two minus signs has head sum at most T-2(e+f), since e,f are the smallest heads, so cannot succeed by the second condition. The all-plus pattern and the four singleton flips of c,b,e,f always exceed t even at W=-R, by the third condition and ordering. This leaves only the q singleton, proving both formulas at exact knots. The finite tail attains -R with positive probability (or equals zero when empty), making the upper-equality conditions necessary as well as sufficient. No marginal budgets are treated as a joint distribution. All signs, normalization and the tail itself are actual.

Without the third condition, the first two alone already yield the weaker but still useful \(\le\)6/64 bound by counting possible cylinders. The third condition supplies the exact five-fixed-one-variable formula.

\subsection*{A quantified heterogeneous neighborhood with arbitrary finite tails}

All finite decimals in this note are exact rationals. Choose independently

\begin{quote}\small q in [.4199,.4201],\end{quote}
\begin{quote}\small c in [.4019,.4021],\end{quote}
\begin{quote}\small b in [.2999,.3001],\end{quote}
\begin{quote}\small e in [.2499,.2501],\end{quote}
\begin{quote}\small f in [.1999,.2001].\end{quote}

Choose any finite nonnegative remainder z1,...,zm, sorted within itself, with0<R=sum zj\(\le\).01, and put w=sum zj\textasciicircum{}2. Define

\begin{quote}\small p=sqrt(1-q\textasciicircum{}2-c\textasciicircum{}2-b\textasciicircum{}2-e\textasciicircum{}2-f\textasciicircum{}2-w).\end{quote}

This is an actual normalized family, not independently selected head and variance budgets. Since w\(\le\)R\textasciicircum{}2\(\le\).0001, direct rational squaring gives

\begin{quote}\small .46908155 <= p\textasciicircum{}2 <= .46981035,\end{quote}
\begin{quote}\small .6848 < p < .6855.\end{quote}

The root bounds follow from .6848\textasciicircum{}2=.46895104 and .6855\textasciicircum{}2=.46991025. The radicand is positive. Every coordinate is sorted because p>\allowbreak{}.6848>\allowbreak{}q\(\ge\).4199>\allowbreak{}c\(\ge\).4019>\allowbreak{}b\(\ge\).2999>\allowbreak{}e\(\ge\).2499>\allowbreak{}f\(\ge\).1999>\allowbreak{}zj. The third coefficient remains in [.40,.405]. The chamber is strictly negative because

\begin{quote}\small p+q+c-b < .6855+.4201+.4021-.2999=1.2078<1.4<t.\end{quote}

The three cylinder hypotheses hold uniformly on this whole neighborhood:

\begin{quote}\small T-2p+R\end{quote}
      =q+c+b+e+f-p+R
      <1.5725-.6848+.01=.8977<t;

\begin{quote}\small T-2(e+f)+R\end{quote}
      =p+q+c+b-e-f+R
      <.6855+.4201+.4021+.3001-.2499-.1999+.01
      =1.368<t;

\begin{quote}\small T-2c-R\end{quote}
      =p+q-c+b+e+f-R
      >\allowbreak{}.6848+.4199-.4021+.2999+.2499+.1999-.01
      =1.4423>\allowbreak{}1.415>\allowbreak{}t.

Here 1.4<t<1.415 follows by exact squaring. Therefore the six-head formula and \(\le\)3/32 bound apply to every actual arbitrary finite tail in the neighborhood, with literal inclusive atoms retained.

\subsection*{Entire neighborhood is outside the old five-head/concentration gate}

For the first five heads p,q,c,b,e, the old after-five support radius is R5=f+R. Its first cylinder expression is

\begin{quote}\small T5-2q+R5=T-2q+R\end{quote}
      =p-q+c+b+e+f+R
      >\allowbreak{}.6848-.4201+.4019+.2999+.2499+.1999
      =1.4163>\allowbreak{}t.

Thus the first old five-head cylinder hypothesis fails throughout the entire new neighborhood, not only at a sampled witness. This family is not the accepted balanced (p,p,c,c,c,tail) family; its first six heads are all strictly different.

Its after-three support radius and variance satisfy

\begin{quote}\small L3=b+e+f+R \(\ge\).7497,\end{quote}
\begin{quote}\small v3=b\textasciicircum{}2+e\textasciicircum{}2+f\textasciicircum{}2+w \(\le\).19275003.\end{quote}

Hence L3\textasciicircum{}2\(\ge\).56205009>\allowbreak{}.38550006\(\ge\)2v3. The old concentration gate also fails throughout. Arbitrary finite tail length is genuinely allowed: one may take any N positive tail coefficients of size R/N, with normalization recalculated by the exact p formula; no support cap enters the proof.

\subsection*{Actual finite normalization and a threshold-atom stratum}

A simple explicit seven-coordinate example is

\begin{quote}\small (sqrt(469495)/1000, 21/50, 201/500,\end{quote}
     3/10, 1/4, 1/5, 1/1000).

Its squared norm is one because the fixed last five head squares sum to .530504, the tail square is .000001, and p\textasciicircum{}2=.469495. It is strictly sorted and negative as above. Here T-2q=p+.732 and its minimum tail-adjusted value is p+.731>\allowbreak{}1.416>\allowbreak{}t. All six allowed head cylinders therefore qualify for both event conventions, so inclusive and strict probabilities are exactly6/64=3/32. The point is outside the old five-head cylinder and concentration conditions by the uniform neighborhood arguments.

For an actual inclusive atom in the same normalized family, set m=.469496 and k=t-.732, and define

\begin{quote}\small Rstar=(sqrt(2*m-k\textasciicircum{}2)-k)/2,\end{quote}
\begin{quote}\small pstar=sqrt(m-Rstar\textasciicircum{}2).\end{quote}

Use the center fixed heads (.42,.402,.30,.25,.20) and one appended coefficient Rstar. The identity2Rstar\textasciicircum{}2+2kRstar+k\textasciicircum{}2-m=0 gives pstar=k+Rstar, so

\begin{quote}\small T-2q-Rstar=pstar+.732-Rstar=t.\end{quote}

The bounds .682<k<.683 prove .001<Rstar<.01 by squaring: m>\allowbreak{}k\textasciicircum{}2+.002k+.000002 using k<.683, while m<k\textasciicircum{}2+.02k+.0002 using k>\allowbreak{}.682. Thus this point lies in the same neighborhood and is sorted and normalized. At W=-Rstar the q singleton is exactly at threshold. Consequently

\begin{quote}\small P(X\(\ge\)t)=3/32,\end{quote}
\begin{quote}\small P(X>\allowbreak{}t)=11/128.\end{quote}

The probability difference1/128 is the literal atom from that head cylinder and that one tail sign. It is not justified by informal continuity, and replacing >= by > in the conditional formula would erase it.

\subsection*{Exact proposed residual lemma}

Let a finite sorted normalized Rademacher tuple have p=a1\(\ge\)q=a2\(\ge\)c=a3, .4\(\le\)c\(\le\).41, b=a4, t=$\sqrt{2}$, S=p+q+c, u=S-b-t\(\ge\)0. Write Z for the arbitrary finite after-three remainder, L=sum\_\allowbreak{}(i\(\ge\)4)ai, alpha=S-t,

  delta\_\allowbreak{}c=t-S+2c=t-p-q+c,
  delta\_\allowbreak{}q=t-S+2q=t-p+q-c.

On the quantified residual domain

  delta\_\allowbreak{}c\(\le\)L<delta\_\allowbreak{}q,

the inclusive and strict probabilities are exactly

  P(X\(\ge\)t)=[1-P(alpha<Z<delta\_\allowbreak{}c)]/8,
  P(X>\allowbreak{}t) =[1-P(alpha\(\le\)Z\(\le\)delta\_\allowbreak{}c)]/8.

Both are at most 1/8. The lower support boundary is closed deliberately: a mixed gain at Z=L=delta\_\allowbreak{}c is compensated by an actual strict loss. This is new residual coverage, not the old no-gain L<delta\_\allowbreak{}c branch. The upper boundary L=delta\_\allowbreak{}q remains residual for this proof.

\subsection*{Mechanism and proof}

Normalization and c>\allowbreak{}0 give p+q\(\le\)sqrt(2(p\textasciicircum{}2+q\textasciicircum{}2))\(\le\)sqrt(2(1-c\textasciicircum{}2))<t. Therefore

  alpha<c,  delta\_\allowbreak{}c-alpha=2(t-p-q)>\allowbreak{}0.

The seven mixed first-three patterns have largest head value S-2c (the flip of c), and every other mixed pattern has head value at most S-2q. Hence L<delta\_\allowbreak{}q strictly excludes all six other mixed rows, including their possible threshold atoms. The sole possible mixed gain is P(Z\(\ge\)delta\_\allowbreak{}c). It is genuinely allowed because L\(\ge\)delta\_\allowbreak{}c and the finite tail reaches L with positive probability.

Reflecting the all-plus conditional loss by exact symmetry gives

  8P(X\(\ge\)t)=1-P(Z>\allowbreak{}alpha)+P(Z\(\ge\)delta\_\allowbreak{}c).

Since delta\_\allowbreak{}c>\allowbreak{}alpha, the inclusive gain event \{Z\(\ge\)delta\_\allowbreak{}c\} is contained in the STRICT loss event \{Z>\allowbreak{}alpha\}. Their set difference is precisely \{alpha<Z<delta\_\allowbreak{}c\}, proving the first formula. For the strict event, the gain is \{Z>\allowbreak{}delta\_\allowbreak{}c\} and the loss is \{Z\(\ge\)alpha\}; their difference is the CLOSED interval \{alpha\(\le\)Z\(\le\)delta\_\allowbreak{}c\}, proving the second. No probabilities are approximated, no atom is lowered, and no independent marginal budgets are combined. The mechanism is actual nested-event compensation.

Within this lemma inclusive equality is equivalent to the actual tail having no atom in (alpha,delta\_\allowbreak{}c); strict equality is equivalent to no atom in [alpha,delta\_\allowbreak{}c]. These are exact necessary-and-sufficient tail-law conditions, not a new global support equality classification or an assertion that every such abstract gap is realizable under all coefficient constraints. The probability atom at X=t has mass [P(Z=alpha)+P(Z=delta\_\allowbreak{}c)]/8.

\subsection*{Constructive arbitrary-tail tube with a constant exact probability}

Choose any q in[499/1000,501/1000], c in[2/5,401/1000], and five actual tail coefficients r1,...,r5 in[139/1000,141/1000]. Append ANY finite nonnegative sequence z with R=sum z\_\allowbreak{}j\(\le\)1/100. Set w=sum z\_\allowbreak{}j\textasciicircum{}2 and

  p=sqrt(1-q\textasciicircum{}2-c\textasciicircum{}2-sum\_\allowbreak{}(i=1)\textasciicircum{}5 r\_\allowbreak{}i\textasciicircum{}2-w).

Sort r internally, and sort z internally if desired. Since every z\_\allowbreak{}j\(\le\).01<.139, the first-three coefficients remain p,q,c and all five r\_\allowbreak{}i precede z. Every one of these vectors is exactly normalized by construction. The following exact bounds establish all premises without treating independent budgets as automatically feasible:

  .488693\(\le\)p\textasciicircum{}2\(\le\).494394, hence .699<p<.704;
  1.598<S<1.606, hence .183<alpha<.192;
  .609<delta\_\allowbreak{}c<.618, and delta\_\allowbreak{}q>\allowbreak{}.808;
  .695\(\le\)L=sum r\_\allowbreak{}i+R\(\le\).715.

For these comparisons use 707/500<t<283/200 (1.414<t<1.415), each verified by squaring. The lower p\textasciicircum{}2 bound subtracts .501\textasciicircum{}2+.401\textasciicircum{}2+5(.141)\textasciicircum{}2+.01\textasciicircum{}2 from one; the upper bound subtracts .499\textasciicircum{}2+.4\textasciicircum{}2+5(.139)\textasciicircum{}2. Their comparison with .699\textasciicircum{}2 and .704\textasciicircum{}2 is strict.

Sorting is p>\allowbreak{}q>\allowbreak{}c>\allowbreak{}r\_\allowbreak{}i>\allowbreak{}z\_\allowbreak{}j, and the positive chamber holds because alpha>\allowbreak{}.183>\allowbreak{}b\(\le\).141. Moreover delta\_\allowbreak{}c<L<delta\_\allowbreak{}q, so the new residual lemma applies and at least one mixed-head gain has positive probability.

In fact both probabilities are constant throughout this tube:

  P(X\(\ge\)t)=P(X>\allowbreak{}t)=27/256.

To prove it, condition on the signs of the five r\_\allowbreak{}i, while permitting every possible extra-tail value in[-.01,.01]. If at most one r\_\allowbreak{}i is negative, Z\(\ge\)4(.139)-.141-.01=.405>\allowbreak{}alpha. If at least two are negative, Z\(\le\)3(.141)-2(.139)+.01=.155<alpha. Thus the exact loss probability is P(Z>\allowbreak{}alpha)=P(Z\(\ge\)alpha)=(1+5)/32=6/32.

For the gain cut delta\_\allowbreak{}c, all five positive give Z\(\ge\)5(.139)-.01=.685>\allowbreak{}delta\_\allowbreak{}c. Any negative r\_\allowbreak{}i gives Z\(\le\)4(.141)-.139+.01=.435<delta\_\allowbreak{}c. Thus P(Z\(\ge\)delta\_\allowbreak{}c)=P(Z>\allowbreak{}delta\_\allowbreak{}c)=1/32. Substituting in the exact event identity gives [1-6/32+1/32]/8=27/256. These inequalities are uniform over all finite extra-tail lengths and all their sign patterns, so this is a complete arbitrary-tail theorem, not a finite diagnostic. Neither alpha nor delta\_\allowbreak{}c is an atom in this tube.

\subsection*{Genuine added coverage}

Every vector in the tube lies outside the old L<delta\_\allowbreak{}c branch, because L\(\ge\).695>\allowbreak{}delta\_\allowbreak{}c. It also lies outside the supplied concentrated-remainder condition: after-three variance v3\(\le\)5(.141)\textasciicircum{}2+.01\textasciicircum{}2=.099505, while L\textasciicircum{}2\(\ge\).695\textasciicircum{}2=.483025>\allowbreak{}2v3. Thus the old concentration result cannot be its proof. The heads are heterogeneous, with p>\allowbreak{}.699,q about.5,c about.4, rather than the old balanced (p,p,c,c,c,tail) family.

It even fails the supplied generic five-head cylinder conjunction. If b,e are its two largest r\_\allowbreak{}i and R5 is the remaining tail radius, the second forbidden expression is

  T5-2(b+e)+R5=S+L-2(b+e)>\allowbreak{}1.598+.695-4(.141)=1.729>\allowbreak{}t.

A literal positive-extra-tail witness is

  (sqrt(491999)/1000,1/2,2/5, five copies of7/50,1/1000).

Its squared norm is491999/1000000+1/4+4/25+5(49/2500)+1/1000000=1. It has nine nonzero coefficients, lies in the tube, has positive u, and its inclusive and strict probabilities are27/256. With the final coefficient zero the first coefficient becomes sqrt(123/250), giving the eight-support boundary control; the arbitrary extra-tail version is the actual new unbounded-support family.

\subsection*{Single-row audit}

Put t=$\sqrt{2}$, alpha=p+q+c-t, d\_\allowbreak{}c=2c-alpha, d\_\allowbreak{}q=2q-alpha and let Z be the after-three finite Rademacher tail with support radius L. Normalization and c>\allowbreak{}0 imply p+q\(\le\)sqrt(2(1-c\textasciicircum{}2-EZ\textasciicircum{}2))<t. Therefore alpha<c and d\_\allowbreak{}c>\allowbreak{}alpha strictly, including u=0 and zero remainder variance.

If d\_\allowbreak{}c\(\le\)L<d\_\allowbreak{}q, only the singleton flip of c can contribute among the seven mixed head rows. All other rows have thresholds at least d\_\allowbreak{}q. Exact symmetry and nested events give

\begin{quote}\small 8 P(X\(\ge\)t) = 1-P(alpha<Z<d\_\allowbreak{}c),\end{quote}
\begin{quote}\small 8 P(X>\allowbreak{}t)  = 1-P(alpha\(\le\)Z\(\le\)d\_\allowbreak{}c).\end{quote}

These identities preserve threshold atoms. Inclusive equality holds precisely when the open interval (alpha,d\_\allowbreak{}c) contains no tail atom; strict equality precisely when the closed interval [alpha,d\_\allowbreak{}c] contains no tail atom. At L=d\_\allowbreak{}c, the singleton-c gain at the maximal tail atom is compensated by its inclusion in the strict loss event Z>\allowbreak{}alpha. At L=d\_\allowbreak{}q, another gain row may open, so that face is not included. If q=c, the asserted residual interval is empty; no tie is silently assigned a single row. Ties p=q cause no problem while L<d\_\allowbreak{}q. The condition u=0 is harmless because the proof uses alpha<c rather than alpha>\allowbreak{}b. If the entire remainder has variance zero, L=0 and this residual interval is empty on the positive c strip.

The proposed family q=.43, c=.402, .60\(\le\)L\(\le\).61 and .013\(\le\)w=EZ\textasciicircum{}2\(\le\).014, with p=sqrt(.653496-w), is valid. It has .799<p<.801, so .585<d\_\allowbreak{}c<.588 and .641<d\_\allowbreak{}q<.644, using 1.414<t<1.415. Thus d\_\allowbreak{}c<L<d\_\allowbreak{}q. Since every tail coefficient is at most sqrt(w)<.119, sorting holds and u=alpha-b>\allowbreak{}.799+.832-1.415-.119=.097>\allowbreak{}0. Also L\textasciicircum{}2\(\ge\).36>\allowbreak{}2w. A concrete continuum uses 27 equal tail coefficients L/27 for .60\(\le\)L\(\le\).61. Arbitrarily long positive tails also occur: take 26 coefficients .59/26 and K coefficients .01/K, K\(\ge\)1, giving L=.60 and w=.3481/26+.0001/K in [.013,.014]. Recompute p for each finite tail.

\subsection*{Two-row injection theorem}

For p>\allowbreak{}q\(\ge\)c>\allowbreak{}0, retain d\_\allowbreak{}c and d\_\allowbreak{}q, and put

\begin{quote}\small d\_\allowbreak{}p=2p-alpha,  d\_\allowbreak{}qc=2(q+c)-alpha.\end{quote}

Write the after-three tail as Z=b*epsilon+W, with b>\allowbreak{}0 one of its coefficients and epsilon an independent uniform sign. Assume

\begin{quote}\small d\_\allowbreak{}q\(\le\)L<min(d\_\allowbreak{}p,d\_\allowbreak{}qc),\end{quote}
\begin{quote}\small L-2b<d\_\allowbreak{}c,\end{quote}
\begin{quote}\small d\_\allowbreak{}q-2b>\allowbreak{}alpha.\end{quote}

Normalization implies d\_\allowbreak{}c>\allowbreak{}alpha, as above. The possibility q=c is allowed: its two singleton head rows have the same tail gain event but remain distinct head rows, and the two maps below still have disjoint images. Ties p=q cannot satisfy d\_\allowbreak{}q\(\le\)L<d\_\allowbreak{}p.

The only mixed head gains are the singleton flips c and q: the singleton-p threshold is d\_\allowbreak{}p; the least double-flip threshold is d\_\allowbreak{}qc; triple flips have still larger threshold. Define G\_\allowbreak{}c=\{Z\(\ge\)d\_\allowbreak{}c\}, G\_\allowbreak{}q=\{Z\(\ge\)d\_\allowbreak{}q\}, and A=\{Z>\allowbreak{}alpha\} on the finite tail sign cube. Map G\_\allowbreak{}c to A identically. A sign vector in G\_\allowbreak{}q must have epsilon=+1, because epsilon=-1 would give Z\(\le\)L-2b<d\_\allowbreak{}c\(\le\)d\_\allowbreak{}q. Flip epsilon on G\_\allowbreak{}q. Its image has

\begin{quote}\small alpha<d\_\allowbreak{}q-2b\(\le\)Z-2b\(\le\)L-2b<d\_\allowbreak{}c.\end{quote}

The flip is injective and measure-preserving; its image is disjoint from G\_\allowbreak{}c. Therefore

\begin{quote}\small P(Z\(\ge\)d\_\allowbreak{}c)+P(Z\(\ge\)d\_\allowbreak{}q)\(\le\)P(Z>\allowbreak{}alpha).\end{quote}

Substitution in the exact first-three identity proves P(X\(\ge\)t)\(\le\)1/8. The same maps send \{Z>\allowbreak{}d\_\allowbreak{}c\} identically and \{Z>\allowbreak{}d\_\allowbreak{}q\} by the sign flip into \{Z\(\ge\)alpha\}, again disjointly. Thus P(X>\allowbreak{}t)\(\le\)1/8 too. Strict inequalities in the assumptions make all endpoint conventions safe; no limiting or continuity argument is used. This is a pointwise injection on sign vectors, including coincidences among distinct tail sums.

An exact improvement term can also be retained. Let B be the disjoint union G\_\allowbreak{}c union flip\_\allowbreak{}b(G\_\allowbreak{}q). Then

\begin{quote}\small 8 P(X\(\ge\)t)=1-P(A\textbackslash\{\}B).\end{quote}

For the strict version use A\_\allowbreak{}s=\{Z\(\ge\)alpha\}, G\_\allowbreak{}c\textasciicircum{}s=\{Z>\allowbreak{}d\_\allowbreak{}c\}, G\_\allowbreak{}q\textasciicircum{}s=\{Z>\allowbreak{}d\_\allowbreak{}q\} and B\_\allowbreak{}s=G\_\allowbreak{}c\textasciicircum{}s union flip\_\allowbreak{}b(G\_\allowbreak{}q\textasciicircum{}s). Then 8 P(X>\allowbreak{}t)=1-P(A\_\allowbreak{}s\textbackslash\{\}B\_\allowbreak{}s). These are exact finite-set equalities, not merely marginal estimates.

\subsection*{Quantified arbitrary-tail domain with both mixed rows active}

Fix q=.43 and c=.402. Allow any finite sorted nonnegative after-three tail satisfying

\begin{quote}\small .66\(\le\)L\(\le\).67,  .049\(\le\)b\(\le\).051,  .020\(\le\)w=sum(tail\_\allowbreak{}i\textasciicircum{}2)\(\le\).022,\end{quote}

and define p=sqrt(.653496-w). All decimals here are exact rational numbers. We have .794<p<.796 because .794\textasciicircum{}2=.630436<.631496 and .796\textasciicircum{}2=.633616>\allowbreak{}.633496. Hence p>\allowbreak{}q>\allowbreak{}c>\allowbreak{}b, norm is exactly one, and

\begin{quote}\small .211<alpha<.214,\end{quote}
\begin{quote}\small .590<d\_\allowbreak{}c<.593,\end{quote}
\begin{quote}\small .646<d\_\allowbreak{}q<.649.\end{quote}

The tail is in the positive regime: u=alpha-b>\allowbreak{}.211-.051=.160>\allowbreak{}0. Both mixed rows can contribute because L\(\ge\).66>\allowbreak{}d\_\allowbreak{}q>\allowbreak{}d\_\allowbreak{}c and the allplus tail sign vector has positive probability. The injection conditions hold uniformly:

\begin{quote}\small L-2b\(\le\).67-.098=.572<d\_\allowbreak{}c,\end{quote}
\begin{quote}\small d\_\allowbreak{}q-2b>\allowbreak{}.646-.102=.544>\allowbreak{}alpha,\end{quote}
\begin{quote}\small d\_\allowbreak{}p>\allowbreak{}1.588-.214=1.374>\allowbreak{}L,\end{quote}
\begin{quote}\small d\_\allowbreak{}qc>\allowbreak{}1.664-.214=1.450>\allowbreak{}L.\end{quote}

This is wholly outside the old branch L<d\_\allowbreak{}c and wholly outside concentration, since L\textasciicircum{}2\(\ge\).4356>\allowbreak{}.044\(\ge\)2w. No old Gaussian/Prawitz table, rank envelope, or computational branch cover is used.

A concrete normalized 24-coordinate witness has p=sqrt(.632391), q=.43, c=.402, b=.05, and twenty further coefficients .0305. Its norm follows from .43\textasciicircum{}2+.402\textasciicircum{}2=.346504 and .05\textasciicircum{}2+20*.0305\textasciicircum{}2=.021105. Its L is .66 and all remaining coefficients lie below b.

Unbounded positive tail lengths are available explicitly: for each integer K\(\ge\)1 take b=.05, nineteen coefficients .60/19, and K coefficients .01/K. Then L=.66 and

\begin{quote}\small w=.0025+.36/19+.0001/K\end{quote}

lies strictly between .020 and .022; ordering holds because .01/K\(\le\).01<.60/19<.05. Define p by the same normalization formula. Each tail is finite and all coefficients are positive. This establishes arbitrary finite length without an unsupported L-versus-variance bound.

\section*{Tools, computation and assurance}
Robert Barritz directed the research and controls release and corrections. OpenAI ChatGPT and Codex systems materially assisted formulation, proof construction, adversarial examination, code, examples, literature comparison and exposition. These roles do not imply human specialist verification. No qualified human technical assessment or formalization is recorded. Prospective specialist understandability was assessed through standalone definitions and proofs, scoped AI audits and separate checking implementations; no actual specialist reading is claimed.

The consolidated V2/V3 proof-aware reviews and the later fresh-context statement-only attack have distinct records. The initial Rademacher and Two-Fan reports were frozen before any proposed proof exposure. The reviewer used the same Codex AI system in a fresh context; no different-model or human review is claimed. Later inspection of the lift proof and the shorter six-support argument is proof-aware. The blind attempt did not universally rederive every theorem, and its finite absence of counterexamples is not universal verification. Original V3 and candidate.1 files remain frozen. This derivative retains their written proofs, with one explicit parameter clause added to the graph gadget proposition.

The work combines written arguments, retained exact certificates and bounded local checks. The latter corroborate finite domains; they do not prove arbitrary-parameter results. Larger historical covers and interval quadrature retain their declared trust obligations and were not recomputed for release preparation. No new unbounded or remote scientific workload was run. Exact commands, scope, outputs, source identities and deeper reproduction instructions accompany the paper. Mathematical status, evidential basis and review record are recorded separately. Global Rademacher threshold extensions and broader graph attachment claims remain outside the stated results.

Technical support remains in the paper-specific edition 2.0-candidate.1 support archive, whose exact identity is listed in the dated audit supplement. The supplement \texttt{RADEMACHER\_\allowbreak{}TWOFAN\_\allowbreak{}STATEMENT\_\allowbreak{}AUDIT\_\allowbreak{}20261010.zip} binds the pre-correction paper files, initial reports, later exposure, scope clarification and current Public Research Assurance Records. Start with its \texttt{README.md}. The exact standard and blank Control Sheet are at \url{https://doi.org/10.5281/zenodo.23219997}. The dated literature screen is bounded; search silence and AI agreement do not establish worldwide novelty. This paper was published on Zenodo on 10 October 2026: \url{https://doi.org/10.5281/zenodo.23287043}. The human author controls subsequent corrections. Publication-status corrections and their exact sources are recorded in \texttt{RADEMACHER\_\allowbreak{}TWOFAN\_\allowbreak{}PUBLICATION\_\allowbreak{}STATUS\_\allowbreak{}CORRECTION\_\allowbreak{}20261010.zip}.

Original contributed material is intended for CC0 1.0 Universal. Historical attributed files retain separately listed notices; external papers and software are linked rather than relicensed. Questions and credible corrections may be sent through \url{https://tally.so/r/XxVr7O}. The public supplement records material omissions and their effects on inspectability.

\end{document}